\documentclass[11pt,twoside]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[a4paper,textwidth=412pt,textheight=660pt,centering,
            headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,microtype,enumitem,fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{31,62,93}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Mortality of four 2x2 integer matrices},
  pdfauthor={Astra 6.3; elicited by Evgeny Naumov},
  pdfsubject={Undecidability of matrix mortality},
  pdfkeywords={matrix semigroups, undecidability, mortality, reachability}}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\setlist{topsep=.45\baselineskip,itemsep=.25\baselineskip,
  parsep=0pt,leftmargin=1.95em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\proofbase}{https://github.com/forever-and-ever/math/blob/c19d50e861d1edb638070f77beffab5ca4d7888e}
\newcommand{\lean}[2]{\href{\proofbase/#1.lean}{\code{#2}}}
\newcommand{\planar}[2]{\lean{planar/Planar/#1}{#2}}

\newcommand{\proj}{\mathbb P^1(\Q)}
\begin{document}

\begin{center}
  {\LARGE\bfseries Mortality of four $2\times2$ integer matrices\par}
  \vspace{11pt}
  Proof discovered by Astra 6.3, elicited by Evgeny Naumov\par
  \vspace{3pt}
  {\small \href{https://orcid.org/0009-0009-2454-9894}{ORCID 0009-0009-2454-9894}\par}
  \vspace{5pt}
  {\small 25 December 2026\par}
\end{center}
\thispagestyle{plain}

\begin{abstract}
We construct three fixed nonsingular integer $2\times2$ matrices
and a fixed rational line $C$ such that the following problem is
undecidable: given a rank-one integer matrix with image $C$, can
a product of the four matrices be zero?

The three fixed matrices act on the rational projective line.
Two of them read a stream of digits. There are two ways to read a zero,
one of which also writes a fixed pattern into the unread digits.
The position of a write selects a transition of a finite automaton.
The third matrix changes the denominator of the register, allowing
the automaton to check division of an unbounded distance between digits.
\end{abstract}

\section{Four generators}\label{sec:intro}

A family of square matrices is \emph{mortal} if some nonempty product
of its members, with repetitions allowed, is the zero matrix.
For pairs of integer $2\times2$ matrices mortality is
decidable~\cite{BB,Heckman}. We prove the following.

\begin{theorem}\label{thm:plane}
There are three fixed nonsingular integer $2\times2$ matrices and a
fixed rational line $C$ for which the following problem is undecidable:
given a rank-one integer matrix with image $C$, decide whether adjoining
it to the three matrices gives a mortal family.
\end{theorem}

Thus mortality is undecidable for four integer $2\times2$ matrices,
and hence for any fixed larger number by adjoining distinct
nonzero scalar multiples of a fixed generator.
The case of three remains open. We may work over $\Q$: clearing
denominators separately in each matrix preserves ranks and lines
and multiplies each product by a nonzero scalar.

Quartz, Shevchenko, De Sterck and Liu~\cite{Q} proved undecidability
with $5{,}798$ fixed nonsingular matrices and one rank-one input
of fixed image. We reduce the fixed part of their count to three.
We use their counter encoding and their idea of checking a rational
computation modulo a prime. We do not impose their restriction
that the fixed determinants be $\pm51{,}859$.
A different construction using four primes gives at most
$1{,}517$ matrices in total, with positive determinant for the
fixed generators~\cite[Theorem~1.1 and Section~3]{Claude}.

\paragraph{Where does the computation fit?}
The rank-one matrix turns a zero product into a test of whether
a word in the other three matrices takes one line to another.
We store an integer as the distance between nonzero digits of the
slope of a line in a suitable coordinate. A finite automaton can
test whether this distance is divisible by three, but cannot count
out a third of an arbitrary distance. Instead we guess a split
$a+b$ and use the denominator to arrange a cancellation between
terms of exponents $a-b$ and $b$. The cancellation certifies $a=2b$.

Section~\ref{sec:distance} develops this arithmetic, starting from
a graph on positive integers whose reachability problem is proved
undecidable in Appendix~\ref{sec:source}. Section~\ref{sec:plane}
builds the three projective maps and shows why \emph{arbitrary}
successful words must follow the intended arithmetic.
Appendix~\ref{sec:verification} gives the end-to-end Lean proof
and instructions for checking it.

\section{When does a product vanish?}\label{sec:lines}

Suppose one of the letters is $S=cr$, a nonzero column times a nonzero
row. Then
\[
                       SWS=(rWc)S.
\]
In particular, a product containing two copies of $S$ can test whether
the intervening word carries $c$ into the kernel of $r$.

\begin{lemma}\label{lem:cut}
Adjoin $S=cr$ to any family of square matrices of the same size over
$\Q$. The enlarged family is mortal if and only if $rWc=0$ for a
possibly empty word $W$ in the original family.
\end{lemma}
\begin{proof}
Given a zero product, put one more $S$ at each end. Splitting at every
$S$ writes the result as a product of scalars times $S$, so one scalar
vanishes. The displayed identity proves the converse.
\end{proof}

Here and below a word also denotes its product. A matrix acts on columns,
so the rightmost letter acts first. If the original matrices are
nonsingular and planar, the lemma asks whether the line $\Q c$ can
reach $\ker r$ in $\proj$. An empty word tests equality of the two lines.

\section{Computing with a distance}\label{sec:distance}

Our graph has a fixed starting point;
the target encodes the input.

\begin{lemma}[Length graph]\label{lem:length}
There are positive integers $\sigma,\xi,\chi$, a periodic set
$\mathcal L$ of positive integers containing $\sigma$, and a computable
map $i\mapsto m_*\in\mathcal L$ with $m_*>\sigma$ for which the
following reachability problem is undecidable. Start at $\sigma$, stay
in $\mathcal L$, and try to reach $m_*$. A move $m\to n$ is either
\begin{equation}\label{eq:translation}
                      n=m+\sigma
\end{equation}
or, for $j=2$ or $3$,
\begin{equation}\label{eq:drop}
       (j+1)(n+\chi)=j(m+\xi),\qquad 2j\mid n+\chi,\qquad n>2\chi .
\end{equation}
More precisely, reachability is equivalent to halting of a fixed
universal two-counter machine on input $i$.

The constants can be chosen with $\sigma>10^4$ and $\chi$ even,
$\chi>10^4\sigma$. Put
\[
 h=41\sigma,\qquad y_m=41(m+\xi)+504.
\]
Then $h\equiv41\pmod{82}$, $y_0>9700h$,
and
\[
         200h<41(\chi-\xi)-168<41(\chi-\xi)-126<201h.
\]
\end{lemma}

The proof is in Appendix~\ref{sec:source}. The reason for the
fractions in~\eqref{eq:drop} is easiest to see on reversing a path. The multipliers become
$3/2$ and $4/3$. On data of the form $2^a3^b$ they transfer units
between the exponents. Doing one of each in either order doubles
the data, but the choice of order can record a bit of finite control.

\subsection{Pulses and reflections}

Let $Z$ be a positive rational less than $10^{-6}$, divisible by
$p_0=51859$ in $\Z_{(p_0)}$. Here $\Z_{(p)}$ is the ring of
rationals \emph{integral at} $p$: their reduced denominators are
prime to $p$. A unit has numerator prime to $p$ as well.
For example, if
\[
            z=d+Zu,\qquad |d|\le100,\quad d\in\Z,
\]
and $u$ is integral at $p_0$, reduction modulo $p_0$ determines $d$.
A real bound on $u$ will also be useful. We check such bounds as
digits are needed, not for an infinite expansion of $z$.

Encode $m$ by $-Q_{y_m}$, where
\[
                 Q_y=\frac{Z^y}{1+Z^y}.
\]
The expansion of $-Q_y$ starts with $-Z^y+Z^{2y}-Z^{3y}+\cdots$.
We call each nonzero digit a \emph{pulse} and measure its gap from
the previous pulse or the current origin. Store $z=A/B$ as a pair.
Reading a pulse of sign $e$ at gap $k$ removes $eZ^k$ and moves
the origin forward by $k$:
\begin{equation}\label{eq:pulse}
           (A,B)\longmapsto (A/Z^k-eB,B).
\end{equation}
Thus reading $-1$ at gap $y$ takes $-Q_y$ to $Q_y$; reading $+1$
at the same gap takes it back. We may measure $y$ modulo any fixed
integer as often as we like without changing the register. In particular
a finite automaton can check whether $y=y_m$ for some $m\in\mathcal L$.
We call these gaps \emph{addresses}. All have residue 12 modulo 41.

What should happen to an address in one move? Translation
adds $h$. For a move~\eqref{eq:drop}, substitution gives
\begin{equation}\label{eq:addressmove}
       y_n=\frac{j}{j+1}\,y_m-f_j,\qquad
       f_j=41(\chi-\xi)-\frac{504}{j+1}.
\end{equation}
The delay $f_j$ is fixed. The fraction is harder.
We can guess a split $y_m=a+b$, keep $a$ and throw away $b$.
But how can we insist that $a=jb$? We have to keep some trace of
$b$ long enough to compare the two parts.

The operation that changes a gap is the involution
\begin{equation}\label{eq:reflect}
       \varphi(z)=\frac{z}{z-1},\qquad
       (A,B)\longmapsto(-A,B-A),
\end{equation}
called a \emph{reflection}. Waiting $b$ blank ticks before reflecting
first divides $A$ by $Z^b$. Consider the input $(Z^{a+b},1+Z^{a+b})$.
After the wait and reflection it is $(-Z^a,1-Z^a+Z^{a+b})$.
The next pulse is negative at gap $a$. Remove it: the numerator is
$-Z^a+Z^{a+b}$. Remove a second negative pulse at the same gap.
The numerator is now
\[
                    Z^b-Z^a+Z^{a+b}.
\]
The denominator has kept both pieces.

Suppose $b<a$. Reflect immediately, read a negative pulse at $b$,
and inspect the numerator:
\[
 \begin{aligned}
 (Z^b-Z^a+Z^{a+b},1-Z^a+Z^{a+b})
    &\longmapsto(-Z^b+Z^a-Z^{a+b},1-Z^b)\\
    &\longmapsto(Z^{a-b}-Z^a-Z^b,1-Z^b).
 \end{aligned}
\]
Two terms cancel precisely when $a=2b$. In that case only $-Z^a$
remains; one more reflection makes it $+Z^a$, ready for row 3 of
Table~\ref{tab:division}. We will force this cancellation or its
analogue for $a=3b$. Neither the matrices nor the control can test
$a=2b$ directly.

\subsection{The choices after a reflection}\label{sec:division}

A reflection erases the control state. The next
instruction must be recoverable from the first pulse, even if the
reflection is repeated before that pulse. Write $P=Z^h$;
call $h$ ticks a \emph{beat}. A reflection followed by $l\ge0$
further reflections one beat apart is a \emph{burst}. If its input
is $(Z^k v,B)$ and $f=k-lh>0$, its output is $(sZ^fv,B')$, where
\begin{equation}\label{eq:burst}
 s=(-1)^{l+1},\qquad
 (1+P)B'=(1+P)B+(sZ^f-Z^{k+h})v .
\end{equation}
This is the alternating geometric sum of the changes to the
denominator. Whatever the number of reflections, the gap still has
the same residue modulo 41.

The address $y_m$ and the timers $f_2,f_3$ have residues $12,37,38$
modulo 41. Reserve these three phases for the first pulse after
a burst. At any other phase the first pulse must start a row of
Table~\ref{tab:division}. The choice of 504 in $y_m$ gives
$504/3\equiv4$ and $504/4\equiv44\pmod{82}$, the two waits that
will split an address of residue 12 into $8+4$ or $50+44$ modulo
82. Doubling the modulus keeps track of the sign: the first gap $f$
in every row is even, so the parity of $k$ determines $s$ since
$h$ is odd.

A signed entry gives the sign and the gap \emph{modulo 82},
independently at each pulse.
For example $+8,+4$ asks for a positive pulse at a gap congruent to 8,
then a positive pulse at a gap congruent to 4.
A dot reflects immediately. A wait takes the stated residue modulo 82
and ends in a reflection. Payment leaves the table. Every pulse gap
and every delayed wait here exceeds $4h$.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rlcll@{}}
\toprule
 &\multicolumn{2}{c}{Instructions}&
 \multicolumn{2}{c}{An exact run, in units of $b$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
 &Pulses&Action&Pulses&Action\\
\midrule
1 & $-8,-8$       & dot    & $-2,-2$      & dot\\
2 & $-4$          & dot    & $-1$         & dot\\
3 & $+8,+4$       & wait 4 & $+2,+1$      & wait 1\\
4 & $+4,-8$       & pay    & $+1,-2$      & pay\\
\addlinespace
5 & $+50$         & wait 6 & $+3$         & wait 2\\
6 & $+44,-6$      & wait 44& $+1,-2$      & wait 1\\
7 & $-6,+12,-44$  & dot    & $-2,+4,-1$   & dot\\
8 & $-44,+6,-50$  & pay    & $-1,+2,-3$   & pay\\
\bottomrule
\end{tabular}
\caption{The first signed residue chooses a row. After a reflection
any row, or a reserved exit, is again possible. Only the two example
runs on the right follow consecutive rows.}\label{tab:division}
\end{table}

Here is the exact sense in which this table forces division.
The hypothesis is local so that it can be applied before we know the next gap.

\begin{lemma}[Division]\label{lem:division}
Let $a,b>4h$. Enter at a reflection on
\begin{equation}\label{eq:entry}
       (dZ^a,1+Z^{a+b}),\qquad
       (a,b,d)\equiv(8,4,+1)\ \text{or}\ (50,44,-1),
\end{equation}
with congruences modulo 82 on the first two entries and equality on
the last. If this position has a successful continuation obeying the
observation rule below, then $a=2b$ in the first case and $a=3b$ in
the second. In either case there is a successful continuation at
payment on $(Z^a,1+Z^a)$. Conversely each indicated ratio admits a
run to this payment.
\end{lemma}

\paragraph{Observation rule.}
Success is any predicate on a position in Table~\ref{tab:division}
and a pair of rational coordinates. Positions include the moment just
before a reflection, the instructions within a row, and payment.
The \emph{mass} of a Laurent polynomial is the sum of the absolute
values of its coefficients. Test the rule only on successful positions
of the form
\[
      (Z^k v,B),\quad k>0,\quad v=e+Zu,\quad
      u\text{ integral at }p_0,\quad 0<|e|<100,\quad e\in\Z ,
\]
where $v,B$ are values of integer Laurent polynomials in $Z$ of
mass at most 800 each. Before a reflection omit the test when
$k\equiv12\bmod41$; before a wait of residue $r$ omit it when
$k-r\equiv12\bmod41$. These omissions weaken the hypothesis: the certificate
never has to inspect a return to the register at those positions.

The rule requires $k>4h$ and the appropriate one of the following.
\begin{itemize}
\item At a pulse inside a row, $(e,k)$ must match the instruction
and there must be success at the next position on $(v-eB,B)$.
\item At a wait there must be an allowed delay $t>4h$ with
$k-t>4h$, and success just before reflection on $(Z^{k-t}v,B)$.
\item At a reflection, a reserved phase of $k$ suffices. Otherwise
the burst must give a first pulse $se$ at an even gap $f>4h$,
starting an allowed row. There must be success after this pulse
on $(sv-seB',B')$ from~\eqref{eq:burst}, with both entries multiplied
by $1+P$ if there were extra reflections.
\item At payment there is no further requirement.
\end{itemize}
The common factor in the third clause clears the denominator in
\eqref{eq:burst}. It does not alter the represented point.

\begin{proof}[Proof of Lemma~\ref{lem:division}]
We describe the finite case calculation, including what is checked
by computer. Its variables are exponents, not matrix entries. Start
with the two cases of~\eqref{eq:entry}. At each position keep the
numerator and denominator as sums of terms $cZ^L$ with $L$ an affine
integer form in $a,b,h$ and the gaps introduced so far. A case
consists of these sums and linear inequalities on the variables,
each of which has a fixed residue modulo 82.

Compare exponents by splitting on $L_1-L_2\ge0$ or
$L_2-L_1\ge1$. Combine terms with equal exponents. A pulse step
certifies a positive least exponent $k$, the total coefficient $e$
there, strict inequalities for the later terms, both mass bounds,
and the phase restriction. These checks justify application
of the observation rule. A case with $k\le4h$ then closes by
contradiction. Otherwise take \emph{all} successors in the rule,
introducing a fresh variable for a wait. For example the two powers
$Z^{a-b}$ and $Z^b$ in the calculation above separate the regions
$a<2b$, $a=2b$, $a>2b$. Only in the middle region can they be removed
before seeking the next pulse.

There is no iteration over burst length. Since $h$ is odd and $f$
even, $s=-1$ for even $k$ and $s=1$ for odd $k$. For a single
reflection use $f=k$. For longer bursts allow \emph{every} even
$f>4h$ congruent to $k$ modulo 41 with $k-f\ge2h$ for even $k$,
$k-f\ge h$ for odd $k$. This enlarges the search, dispensing with
the condition $h\mid k-f$. Use the cleared formula~\eqref{eq:burst}.
A possible reserved exit could not be discarded by this calculation.
At payment require the two sums to be exactly $Z^a$ and $1+Z^a$,
and certify both inequalities of $a=2b$ or $a=3b$.

The certificate \planar{Splits}{Splits} in~\cite{Lean} consists of
35 splits, 15 identifications of equal exponents, 89 pulse steps and
two payment checks. Its checker \planar{Tickets}{Tickets} proves
inequalities by adding earlier bounds and rounding in the known
residue classes. It replaces each case by its list of successors;
starting with both initial cases the final list is empty. The
implication for an arbitrary success predicate is
\planar{ExactDivisions}{classify\_off\_register}. The residues in
\eqref{eq:entry} distinguish the two ratios.

For the converse put $X=Z^b$ and use one reflection at a time. In
rows 1--4 the first two dots give, successively,
\[
     (-X+X^2-X^3,1-X),\qquad (X^2,1-X+X^2).
\]
The wait and reflection give $(X,1+X^2)$, and row 4 gives
$(X^2,1+X^2)$. For rows 5--8, starting at $(-X^3,1+X^4)$, the
two waits and the dot give
\[
\begin{split}
 &(X+X^2,1+X+X^2+X^3+X^4),\\
 &(-X^2-X^3,1+X+X^4),\qquad (-X+X^3-X^4,1+X^3).
\end{split}
\]
Row 8 gives $(X^3,1+X^3)$. Each equality follows by
\eqref{eq:pulse} and~\eqref{eq:reflect}, with the gaps on the
right of Table~\ref{tab:division}.
\end{proof}

\paragraph{Bounds for reading a pulse.}\label{sec:bounds}
Success will require $B\equiv1\bmod Z$ at
$p_0$. Then the Laurent polynomials $v,B$ in the observation rule
have no negative powers after terms are collected. Otherwise divide
by the lowest power and reduce modulo $p_0$: a nonzero coefficient
of magnitude at most 800 would be divisible by $p_0$. The same
argument gives constant terms $e,1$.

This control persists however long a burst lasts. As long as the
remaining gap $f$ is positive, the numerator in~\eqref{eq:burst},
divided by $Z^f$ and multiplied by $1+P$, has mass at most 1600.
The cleared denominator has mass at most 3200 and constant term one.
Thus, writing the two resulting polynomials again as $v,B$ and the
current leading digit as $e$, we have
\begin{equation}\label{eq:prices}
   \left|\frac vB\right|<2000,\qquad
   \left|\frac{v-eB}{ZB}\right|
      \le\frac{1600+99\cdot3200}{1-3200Z}<10^6 .
\end{equation}
Both fractions are integral at $p_0$.
These estimates cover a blank and the first digit after a pulse,
respectively. They make no assertion about the rest of the expansion.

\subsection{Which bursts can succeed?}\label{sec:fees}

We still have to add $\sigma$ and to account for the shifts in
\eqref{eq:drop}. Both tasks require controlling the number of
reflections. In Section~\ref{sec:plane} we justify the following reading conventions.

\begin{enumerate}
\item A prescribed pulse matches the first nonzero digit, in both
gap and sign. A delayed reflection may intervene strictly earlier,
not at a pulse it has not predicted. Consecutive reflections are
one beat apart. The first pulse after a burst has gap greater than $4h$.
\item At residue 12 modulo 41 after a burst, a positive pulse starts
a register test. A negative pulse must first be followed by a positive
one. A register test requires at least one
negative-positive pair. All these gaps exceed $4h$.
\item At residues 37 and 38 the gaps must be exactly the respective
delays $f_2,f_3$ from~\eqref{eq:addressmove}. Call these \emph{timer
gaps}. Consume the pulse of either sign and reflect immediately.
\end{enumerate}

\paragraph{Detecting an extra beat.}
Suppose a burst starts on $(dZ^k,B)$ with $d=\pm1$. With the notation
of~\eqref{eq:burst}, suppose $l\ge1$, $f>4h$ and
$B-1=O(Z^{f+h+1})$. Here and in the calculations below $O(Z^i)$
denotes a multiple of $Z^i$ with bounded quotient integral at the
prime being used. Then after the first pulse the numerator is
\begin{equation}\label{eq:extra}
            sd(1-B')=-Z^f+Z^{f+h}+O(Z^{f+h+1}).
\end{equation}
Indeed $k+h\ge f+2h$, so the first two terms come from expanding
$1/(1+P)$ in~\eqref{eq:burst}. The denominator $B'$ is $1+O(Z^f)$.
If the phase is 12, a negative first pulse cannot be followed by
the required positive pulse. A positive first pulse
is followed by a negative at gap $f$; removing it exposes a positive
pulse only $h$ ticks away, since $f>h$. This also fails.
In particular no extra reflection is possible when loading a single
term $-Z^k$ of phase 12. With one reflection this term becomes $Q_k$,
whose positive pulse leaves $-Q_k$.

\paragraph{Increasing the register.}
Let $y>4h$ have phase 12 and write $X=Z^y$. Start a burst on
$(-PX,1+X)$. With exactly one extra reflection the transformations are
\[
       (-PX,1+X)\longmapsto(PX,1+X+PX)
                   \longmapsto(-X,1+PX).
\]
Reading a negative at $y$ leaves $Q_{y+h}$, then a positive at
$y+h$ gives $-Q_{y+h}$. This implements~\eqref{eq:translation}.

For three or more extras~\eqref{eq:extra} applies. With none, the
first pulse is positive and leaves $-X(1+P)/(1+X(1+P))$. Remove
the next negative pulse at $y$: the numerator is $X(1+P)-P$,
with gap only $h$. With two extras the first pulse is positive at
$f=y-h$. If $f>4h$, it leaves
\[
                -\frac{Z^f(1+P^2)}{1+Z^f(1+P^2)} .
\]
After the negative pulse the numerator is $Z^f(1+P^2)-P^2$.
Since $f>4h$ in our construction, the leading term is negative
where a positive pulse is required.

\paragraph{Paying the fixed delay.}
For a division from $y_m\equiv12\bmod82$, start with $Q_{y_m}$
for $j=2$ and $-Q_{y_m}$ for $j=3$. Choose a blank wait $b>4h$
of residue $4$ or $44$ modulo 82, respectively. The gap
$a=y_m-b$ gives~\eqref{eq:entry}. It must exceed $4h$: the phase
is neither a register nor a timer phase and a burst can only shorten
the gap. Lemma~\ref{lem:division} gives $a=jb$ and $Q_a$ at payment.

Require a positive pulse at a gap above $123\chi+378$ and a negative
pulse at a gap above $4h$. Both gaps must be $a$, so we are back at
$Q_a$. Choose a blank wait $t>4h$ congruent to 12 modulo 41.
The next burst starts on $(Z^{a-t},1+Z^a)$. Its phase is 37 or 38;
it must end at gap $f=f_j$.

If there were any extra reflections, \eqref{eq:extra} would apply
since $t>4h$. The compulsory reflection after this timer pulse has
initial gap $f$ and cannot repeat, since only the exact timer gap
is allowed. After the next positive pulse at $f$ the leading term
is $-Z^h$ by~\eqref{eq:extra}: the denominator is $1+O(Z^f)$ and
$f>200h$. Reflecting on this as required leaves
a gap of $h$, too short. Thus $t=a-f$.

For the valid timing put $X=Z^f$ and $T_0=Z^t$. The calculation
from the first reflection to the next register is
\[
\begin{aligned}
 (X,1+T_0X)&\xrightarrow{\varphi}(-X,1+T_0X-X)
       \xrightarrow{-\text{ at } f,\ \varphi}(X-T_0X,1)\\
 &\xrightarrow{+\text{ at } f}(-T_0,1)
       \xrightarrow{\varphi}(T_0,1+T_0).
\end{aligned}
\]
The second timer gap cannot be shortened, and the load at phase 12
cannot have extra reflections. The positive pulse at $t$ gives
$-Q_t$.

\paragraph{Decoding the output.}
Put $c_j=504/(j+1)$. Then $c_2=168\equiv4$ and
$c_3=126\equiv44\pmod{82}$, so $c_j\equiv b\bmod82$. The integer
$n=j(b-c_j)/41-\chi$ satisfies
\[
    a+b=y_m,\qquad a=jb=41(n+\chi)+jc_j,\qquad t=y_n .
\]
These equations give exactly the equality in~\eqref{eq:drop}.
The congruence on $b$ says $2j\mid n+\chi$. The threshold on $a$
gives $n>2\chi$. Conversely, for a move~\eqref{eq:drop} take
$b=41(n+\chi)/j+c_j$. The threshold follows as well: when $j=2$
the value $n=2\chi+1$ is excluded by parity. The input has the
required residue modulo 82. All gaps and delayed waits in the exact
division and payment exceed even $180h$, by Lemma~\ref{lem:length}.
Testing the next address checks legality of the landing.

\section{Four matrices in the plane}\label{sec:plane}

We will give zero two spellings. Reading one spelling simply erases
the zero. Reading the other also adds a fixed number to the unread
tail. The choice of \emph{where} to use the second spelling will
encode a transition of a finite automaton. Two projective maps
suffice for this; the third implements~\eqref{eq:reflect}.

\subsection{Two spellings of zero}

Describe the first two maps by their inverses
\[
                L(z)=\alpha(1-z),\qquad R(z)=1-\beta z .
\]
Thus the actual matrices act by $L^{-1},R^{-1}$. To go from the
source to the target we must express the source as a word in the
\emph{inverse} maps applied to the target. We read this expression
from the outside in. In this section write
\[
 q=-\frac{p_0}{5p_0-1},\quad \rho=q^{14},\quad
 \Sigma=1+\rho T,\quad
 \beta=\frac{1+q+\rho\Sigma}{1+q^2},\quad
 \alpha=-\frac{q}{\beta^2}.
\]
The parameter $T$, integral at $p_0$ with $|T|\le3$, is still free.
Both maps preserve $[0,1]$, since $0<\alpha,\beta<1$.
Modulo $p_0$, $L$ resets to zero and $R$ interchanges zero and one.

Use a decimal digit $n$ as shorthand for $R^n L$. Consider
\[
\begin{array}{c@{\quad}c@{\;}c@{\;}c}
 0&40222222&0233&22\\
 1&40222222&1133&22\\
 \text{write}&40222222&2132&22 .
\end{array}
\]
All three words have 14 letters $L$ and 28 letters $R$ and hence
slope $\rho$. The common prefix has slope $q^8$.
In the middle four digits, changing $0233$ to $1133$ interchanges
the first two letters and adds $1-\alpha\beta$. Changing $0233$
to $2132$ adds
\[
 (1-\alpha\beta)\bigl(1+q-\beta(1+q^2)\bigr)
                  =-\rho\Sigma(1-\alpha\beta).
\]
Let $O$ be the fixed point of the first word and put
$\lambda=q^8(1-\alpha\beta)$. In the coordinate $z=O+\lambda x$ the
three words are therefore
\begin{equation}\label{eq:spell}
         \rho x,\qquad 1+\rho x,\qquad \rho(x-\Sigma).
\end{equation}
Reading from the outside in, the last word removes a zero \emph{and
adds $\Sigma$ to what remains}. Its translation can carry a complete
finite graph.

\begin{lemma}[Bit test]\label{lem:bit}
Suppose every suffix of the inverse word, applied to the target,
has value in $[0,1]$, integral at $p_0$ with residue zero or one.
Suppose also that the empty suffix and every suffix beginning with
the third map have value within $10^{-12}$ of $O$. If the suffix
in hand has value $O+\lambda x$ with
\[
     x=d+\rho t,\qquad d\in\Z,\quad |d|\le450,\quad
       |t|\le2000,\quad t\in\Z_{(p_0)},
\]
then, unless already at the target or the third map, the next
letters form a full word of~\eqref{eq:spell}. In particular they
either remove the bit $d$ and leave $t$, or remove a zero and leave
$t+\Sigma$.
\end{lemma}
\begin{proof}
For an affine prefix $W$ with $k$ letters $L$, put $u=W(0),v=W(1)$.
The candidate $O+\lambda x$ must lie between $u$ and $v$. Since
$p_0^k$ divides the slope, it must also agree with $u$ or $v$ modulo
$p_0^{k+1}$. The interval and the congruence do different jobs.
The interval shortens the list of possible integers $d$, while a
single residue can reject even a prefix with a large real image.

Here are details of a finite check of the prefixes. They use only
rational arithmetic. In this check alone evaluate $O,\lambda,L,R$
at $T=0$ and set $\epsilon=10^{-11}$. This replacement does not
affect any residue through modulus $p_0^{22}$: $T$ first enters
$\beta$ at $\rho^2$ and $p_0^{22}\mid\lambda\rho$.
In the real test $\rho<1.64\cdot10^{-10}$ and
$0<\lambda<2\cdot10^{-6}$. The changes in $\alpha,\beta$ are below
$10^{-18}$ each. On $[0,1]$ a word of length at most 42 thus changes
by at most $42\cdot10^{-18}$; divide this by $1-\rho$ for the bound
on $O$. Together with $|\lambda\rho t|<7\cdot10^{-13}$ and the
possible $10^{-12}$ change at a stop these errors are less than
$\epsilon$.

Start with $W$ empty, $(u,v)=(0,1)$. At each prefix do the following,
in order.
\begin{enumerate}
\item Accept a complete spelling in~\eqref{eq:spell} and go no deeper.
Otherwise intersect $[-450,450]\cap\Z$ with the condition
\[
       \min(u,v)-\epsilon\le O+\lambda d\le\max(u,v)+\epsilon .
\]
Reject an empty list.
\item For $k<8$ or a singleton list, take the least surviving $d$.
Reject if $O+\lambda d$ differs from both $u$ and $v$ modulo
$p_0^{\min(k+1,22)}$. For $k<8$ all candidates have the same residue.
\item If $W$ is nonempty, check that no integer $|d|\le450$ has
$|O+\lambda d-(u+(v-u)O)|\le\epsilon$. This excludes a target or
a third map here. Visit both children using the pairs
\[
             (u+(v-u)\alpha,u),\qquad(v,v+(u-v)\beta).
\]
\end{enumerate}
There are 587 prefixes: 148 interval rejections, 143 residue
rejections, 293 branchings and the three spellings. All checks in
step 3 pass; depth 42 suffices. The corresponding calculation with
rounded intervals is in \planar{Net}{Net} and
\planar{ParserSoundness}{ParserSoundness}.

Finally, a complete spelling is affine with slope $\rho$ in the
original coordinate. Subtract its value at $O$ and cancel $q^8$;
the unread point is integral at $p_0$, so the difference between $d$
and the indicated bit is divisible by $p_0$. It is at most 451 in
absolute value, hence zero. Equation~\eqref{eq:spell} gives the tail.
\end{proof}

\subsection{One write checks an edge}\label{sec:fields}

Consider a finite directed graph with a label $l_j\in\{-1,0,1\}$ on
each vertex $j$. Moving from $i$ to $j$ must read the digit $l_j$.
To put labels on destinations rather than edges, split each vertex
by incoming label. We exclude self-loops, replacing a vertex with
a loop by two alternating copies. Give the vertices distinct powers of two
$v_j\le J$. Every nonzero difference $v_i-v_j$ determines the
ordered pair: for a positive difference its largest power-of-two
divisor is the smaller endpoint.

One logical digit occupies a block of $L_0$ digits of radix $\rho$.
We list digits in order of increasing exponent, starting at zero.
Let $w=3J+1$, $C=4w+3$. The block has the form
\begin{equation}\label{eq:block}
 \underbrace{0\ \dots\ 0}_{C+J}\quad 1\quad
 \boxed{\text{edge}}\quad \boxed{\text{choice}}\quad
 \boxed{\text{digit}}\quad \boxed{\text{digit}+1}\quad 1 .
\end{equation}
Each boxed field has positions $-J,\ldots,2J$. Thus
$L_0=C+J+4w+2$. Set $Z=\rho^{L_0}$.
Choose the write of~\eqref{eq:spell} to be
\[
            \Sigma=1+\rho+\cdots+\rho^{C-2}+\rho^{C-1}I_0 .
\]
Writing on the zero at position $k$, $0\le k\le J$, changes the next
$C-1$ zeros into ones. These can only be read. The remaining effect
of the write, in coordinates at the start of the block, is
$\rho^{C+k}I_0$. We specify the mask $\rho^C I_0$ in the table.
An entry at $r$ in a field moves to $r+k$. The choice $k=v_j$ will
mean that we go to vertex $j$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Field & Before writing & Mask before displacement\\
\midrule
Edge & $1$ at $v_i$ & $1$ at each forbidden $v_a-v_b$\\
Choice & $-1$ at $0$ & $1$ at each $-v_b$\\
Digit & $e$ at $0$ & $-l_b$ at each $-v_b$\\
Digit $+1$ & $e+1$ at $0$ & $-l_b$ at each $-v_b$\\
Next edge & empty & $1$ at $0$\\
\bottomrule
\end{tabular}
\end{center}

Here $e$ is the logical input digit. There is one further background
term in each digit field: put a one at each nonzero $v_a-v_b$ with
$l_b=1$. All unspecified entries are zero. Coincident entries in
the forbidden set are marked just once; in particular zero is
forbidden. Every mask term has block index at least $C$, and the
displacement keeps it in its own field. Its coefficients have
magnitude at most one, so $|I_0|\le2$ and $|T|\le3$ as promised.

For all resulting digits to be bits, the central $-1$ must be
cancelled. Thus a write is compulsory and $k=v_j$ for some $j$.
The old mark is doubled precisely if $i\to j$ is forbidden.
The central input digits $e-l_j$ and $e-l_j+1$ are both bits
precisely if $e=l_j$. Away from the centre the background cancels
every stray subtraction and leaves room for every stray addition,
by uniqueness of nonzero differences. Finally the next block
inherits a single mark at $v_j$.

\paragraph{A rational number carrying the blocks.}
Let $W_0$ be one block of the repeating background, with no state
mark and with $e=0$. Let $M_i$ be the single power of $\rho$ for
the mark at $v_i$. The centre of the first digit field has index
$f_0=C+2J+2w+1$, so $G=\rho^{f_0}(1+\rho^w)$ is the sum of the two
central powers. The point representing
vertex $i$ and signal $A/B$ is
\begin{equation}\label{eq:planarchart}
 \Phi_i(A/B)=O+\lambda\left(\frac{W_0}{1-Z}+M_i+G\frac AB\right).
\end{equation}
Take $A,B$ integral at $p_0$ and $B$ a unit there. If $A=eB+ZA'$
with $A'$ integral, the block operation just described leaves exactly
$\Phi_j(A'/B)$: deleting the block divides the unread part by $Z$,
and the new mark was written into the next block.

\paragraph{The third map.}
Choose a source vertex $i_0$ and a destination $i_1$ for the
reflection. Set $s_0=\Phi_{i_0}(0)$, $s_1=\Phi_{i_1}(0)$, $H=\lambda G$
and $K=h+3$. The third inverse map is
\begin{equation}\label{eq:planeinverse}
              z\longmapsto s_0+Z\frac{s_1-z}{1+(Z^K/H)(s_1-z)} .
\end{equation}
Substitution shows that the forward map takes
\[
            \Phi_{i_0}(ZU/B)\quad\text{to}\quad
            \Phi_{i_1}\left(\frac{-U}{B-Z^K U}\right).
\]
Thus it removes a blank block and applies a reflected shear.
The extra factor $Z^K$ compensates for the position at which we will
allow this operation.

\paragraph{Why the reader cannot lose its place.}
We justify the hypotheses of Lemma~\ref{lem:bit} and exclude
unintended uses of~\eqref{eq:planeinverse}. The final point will be
$\Phi_j(x)$ with $x$ integral at $p_0$ and $|x|\le1$.
Since $f_0<L_0$, the number $Z^K/H$ is divisible by $p_0$ and has
absolute value below $1/4$. Thus the denominator of
\eqref{eq:planeinverse} is a unit on integral arguments and is
bounded away from zero on $[0,1]$. Both the final point and the
image of this interval lie within $10^{-12}$ of $O$ and reduce to
zero modulo $p_0$. Indeed the first $C+J$ digits of each state
are zero; the zero spelling starts with $R^4L$, so $O$ itself has
residue zero. Also $0.46<O<0.47$. Starting with the final point and
applying the inverse letters proves the suffix invariant, including
finiteness of every intermediate coordinate.

A stop or a use of the third map requires a fresh block. For the
third map the point must agree with $s_0$ modulo $Z$ at $p_0$. Cancelling
$\lambda$ in~\eqref{eq:planarchart} loses only eight powers of $p_0$
out of $14L_0$. This comparison still sees the initial zeros, the
first guard 1, the state mark and both central digits. In particular
the vertex must be $i_0$ and the logical digit must be zero. At a stop
the same comparison identifies the vertex; equality then tests the
entire signal.

Suppose the block starts at $\Phi_i(e+ZA'/B)$ with
$|e|\le100$ and $|A'/B|\le10^8$, where $e$ is an integer and $A'/B$
is integral at $p_0$. We verify these bounds below. We show by
induction along a possible reading that the bit test applies up to
the end of the block or to a contradiction.

At most one write is possible at positions $0,\ldots,J$: it
fills the next $C-1$ places with ones. Call any later write
\emph{late}. With no late writes, all coefficients of the block
have magnitude at most 200, by the mask table. Beyond the block
the tail, in coordinates at the next block, has magnitude at most
50: it consists of $W_0/(1-Z)$, at most one mark and $GA'/B$,
with $|G|10^8<1$.

Follow the first late write only as far as the next guard. In the
leading zeros it is fewer than $C$ places from the first guard;
in the fields it is fewer than $C$ places from the final guard.
Every late write up to that guard therefore adds one at each
following place through the guard. No mask from such a write has
yet arrived.

Suppose $c\le201$ late writes have been made. At the next position
the digit is $d=D+c$, $|D|\le200$. Its tail is integral at $p_0$
and has magnitude at most
\[
       \frac{200}{1-\rho}+50+2c<2000 ,
\]
since every suffix of a write has magnitude at most two. Thus
$|d|\le401$ and Lemma~\ref{lem:bit} applies. Another write requires
$D+c=0$, so $c\le200$ before that write. This closes the induction,
starting at $c=0$. At the guard the digit would be $1+c\ge2$.

Nor can a reading stop or use the third map before the contradiction.
At every interior position the next guard is less than $C+J$ places
away and has value between 1 and 202. A fresh block starts with
$C+J$ zeros. The comparison modulo $Z$ distinguishes the two at
the first nonzero coefficient: all coefficients up to the guard
are smaller than $p_0$ in magnitude. This proves the block rule for
arbitrary words. Conversely every legal transition is realized
by~\eqref{eq:spell}, and a legal shear by~\eqref{eq:planeinverse}.

\subsection{Placing the reflection on the clock}

We now specify the finite graph. Its ordinary edges read one
logical digit at a time, counting blanks up to a pulse or a reflection.
A pulse leaves the numerator in~\eqref{eq:pulse} at the pulse time;
the next digit to inspect is one tick later. Consequently the stored
numerator in~\eqref{eq:planarchart} is then the logical numerator
divided by $Z$.

To reflect at logical time $t$ relative to the last origin, enter
$i_0$ by reading the blank at $t+K-2$. Give $i_0$ no ordinary
outgoing edges. The third map consumes the blank at $t+K-1$.
If the original numerator was $A$, the result is
\[
       \left(-\frac{A}{Z^{t+K}},\, B-\frac{A}{Z^t}\right).
\]
This is precisely~\eqref{eq:reflect} at time $t$, with the new
scan starting at index $K$ on the reset clock. Even $t=-h$ is
possible: $t+K-2=1$, the first blank after the preceding pulse.
No physical digit is read backwards.

Use the following transitions; require all pulse gaps and all
positive delays other than repeats of the reflection to exceed $4h$.
\begin{itemize}
\item At the register $-Q_y$ read a negative pulse, checking that
its gap is an address. Read a positive pulse. We are back at $-Q_y$.
For an increase reflect at time $-h$. For a long division require
the positive gap to be $12\bmod82$ and wait $44\bmod82$ to reflect.
\item Alternatively read a third, negative pulse. Either enter the
stop vertex, or require its gap to be $12\bmod82$ and wait
$4\bmod82$ to reflect for a short division.
\item After a reflection either repeat it one beat later, or use
the first pulse to choose a row of Table~\ref{tab:division} or one
of the reserved exits of Section~\ref{sec:fees}. At phase 12 a
negative pulse requires the following positive pulse; there is no
stop at this point. Use the payment test of Section~\ref{sec:fees}.
\end{itemize}
All unspecified digits must be zero. Use a finite counter: store
the count modulo 82 and modulo $41$ times the period of $\mathcal L$;
also store the count itself up to the largest fixed cutoff. The stop
vertex has no ordinary outgoing edge. It and $i_0$ each have a single
incoming label ($-1$ and $0$, respectively), so neither needs copies.
Neither the graph nor its masks depend on the target.
The choice between a stop and a short division is made on the third
pulse, not by testing a variable gap against the input.

\paragraph{Reading a successful word.}
We specify the success predicate for Lemma~\ref{lem:division}.
Fix a bound on the number of remaining matrix letters. In coordinates
$(A,B)$ with $B\equiv1\bmod Z$ at $p_0$, success means that the target
can be reached within this bound from the indicated position, with
physical signal integral at $p_0$. There are two starting positions:
\begin{itemize}
\item Just after a pulse the scan begins at index 1 with signal
$A/(ZB)$. This includes a dot: the graph must still read the blanks
leading to the reflection.
\item At a reflection we also allow the scan to be already at $i_1$,
with index $K$ and signal $-A/(Z^K(B-A))$, provided $A$ is divisible
by $Z^K$ at $p_0$. Here $(A,B)$ are the coordinates \emph{before}
reflection. A delayed reflection will give this second kind of success.
\end{itemize}

By~\eqref{eq:prices}, the bound $10^8$ on the physical tail
holds up to and including the first pulse. Indeed, after a blank the
signal is $v/B$ times a nonnegative power of $Z$; after the pulse
it is $(v-eB)/(ZB)$. Thus the block rule forces blanks up to the
pulse at $k$ and the correct digit there, unless a reflection comes
earlier. The explicit register and timer calculations of
Section~\ref{sec:fees} use smaller bounds.

The blanks needed to reach $i_0$ and to use the shear cannot pass
the leading term. Thus, to reflect at $t$, we need $k-t\ge K$;
the signal after the shear is exactly the second one above, with
$A$ replaced by $Z^{k-t}v$. In a burst this argument repeats only
finitely often, since each shear consumes a letter. The first pulse
must then satisfy the rule at the reset state. In particular the
gap left by a delayed reflection exceeds $4h$ even after any extra
reflections. Reading a pulse or exposing a reflection leaves a
continuation within the same word bound. This proves the observation
rule, also on the cleared pair since $1+P\equiv1\bmod Z$.

An increase starts its burst on $(-Z^{y+h},1+Z^y)$, so
Section~\ref{sec:fees} gives precisely the translation. The two division
choices start on~\eqref{eq:entry}. Apply Lemma~\ref{lem:division}
and then the timer calculation. For induction on word length take
the word bound \emph{after} the opening register pulses: the payment
continuation obtained from the lemma need not be the same word, but
it fits this strictly smaller bound. Thus every success reaches the
stop vertex by a finite sequence of legal length moves. Conversely
the runs of Section~\ref{sec:distance} realize each such move.
In these runs the required blanks for $i_0$ are available: the
first gap after the last reflection exceeds $4h>K$, and each earlier
reflection in its burst has still more room.

\begin{proof}[Conclusion of Theorem~\ref{thm:plane}]
Fix the source line at the initial register for $y_\sigma$. The
destination is the stop vertex with physical signal
\[
                          \frac{Z^{y_{m_*}-1}}{1+Z^{y_{m_*}}}.
\]
Indeed, after the third pulse the logical value is $Q_y$. The
displayed signal is injective as a function of the positive gap,
so a hit tests exactly $y=y_{m_*}$. The two lines are distinct
because the state marks differ. They have integral representatives
computable from the input: for $Z=u/v$, clear the power of $v$ in
the displayed fraction and use the fixed affine chart.
Choose a nonzero column on the source line and a row annihilating the
destination. Their outer product has fixed image. By
Lemma~\ref{lem:cut}, adjoining it to the three cleared forward matrices
gives mortality precisely for the targets in Lemma~\ref{lem:length}
that can be reached.
\end{proof}

\appendix
\section{A computation in one length}\label{sec:source}

We prove Lemma~\ref{lem:length}. Apart from the notation of that
lemma, all symbols in this appendix are local. Follow the
computation \emph{backwards} along the edges of the lemma. We start
with the length representing the input, and aim for $\sigma$.
Translation now subtracts $\sigma$. The two fractions will multiply
part of the length by $3/2$ and $4/3$. If that part is $2^a3^b$,
we have the following two operations:
\[
\begin{array}{c|cc}
 &a&b\\ \hline
 U& a-1&b+1\\
 V& a+2&b-1
\end{array}
\qquad (a,b\ge0\text{ before and after}).
\]
We will use these transfers to simulate a universal machine.
The difficulty is to prescribe their order when the only available
test is on the current length modulo a fixed integer.

\subsection{Two balances}

Use the fixed two-counter machine $U_2$ of Ivanov~\cite{Ivanov} in
the form of~\cite{Q}. It starts at label 1 with counters $(i,0)$
and halts at label 278. Its instructions increment a counter or branch
on zero, decrementing in the nonzero branch. We use the halting
reduction specified in Appendix~\ref{sec:verification}.

First give a finite control two nonnegative balances $x,w$, with
permission to test a balance for zero. Its two strokes are
\[
 L:(x,w)\mapsto(x-1,w+3),\qquad
 R:(x,w)\mapsto(x+5,w-1).
\]
A negative balance is forbidden. At a machine label represent the
counters $u,v$ after $s$ steps by
\[
               (x,w)=(14C,0),\qquad C=2^u3^v55^s .
\]
Why 14? The detour $RL^5$ restores the left balance and adds
$5\cdot3-1=14$ to the right. Here and in this appendix strings
give the order of execution. In the group
\[
                    L(RL^5)^e L^{14q-1}
\]
the initial $L$ supplies enough on the right for the first detour.
The group consumes $14q$ on the left and puts $14(3q+e)$ on the
right. It can be completed exactly when the left balance covers the
cost.

Repeat whole groups until the left balance is zero. Then apply $R$
until the right balance is zero. A complete pass is possible exactly
when $q\mid C$ and replaces $C$ by $5(3q+e)C/q$.
\[
\begin{array}{c|ccccc}
\text{operation}& u{+}{+}&v{+}{+}&u{-}{-}&v{-}{-}&\text{zero branch}\\
\hline
(q,e)&(1,19)&(1,30)&(2,5)&(3,2)&(1,8)\\
\text{multiplier}&55\cdot2&55\cdot3&55/2&55/3&55
\end{array}
\]
In a zero branch count the groups modulo 2 or 3, as appropriate, and
permit the turn only for a nonzero remainder. This works because 55
has neither prime factor. For example, at $u=0$ the number $C$ is
odd. A decrement would have to consume it in twos; the zero branch
consumes it in ones and verifies the odd count.

We obtain a finite directed graph whose vertices prescribe strokes.
An edge can require an empty balance \emph{after} the stroke.
We need no test for a positive balance: a further stroke that
spends from an empty balance is itself impossible. A label vertex
executes the first $L$, common to all its branches. Inside a group
store the destination label, branch, required remainder and position;
a turn vertex executes $R$ and either loops or enters the destination.
The halt vertex executes a final $L$, affordable since $x=14C\ge14$.
Number the vertices by positive integers below $326975$, giving
label $s$ the number $s+1$. Indeed, use codes $300+s$ for turns and
$600+s+280(b+6l)$ for the other vertices, where $b=0,\ldots,5$
indexes the branches (distinguishing the two zero tests), and $l$
packs the remainder and position. The product of the remainder
modulus and the number $14q+6e$ of strokes in a group is at most 194.

\subsection{Writing a control word without changing the transfer}

Give $U,V$ a second action, on a residue $z$ modulo $\sigma$:
\[
                U(z)=\tfrac32 z,\qquad V(z)=\tfrac43 z+1 .
\]
Here $\sigma$ is coprime to six. In either order, one $U$ and one $V$
change $(a,b)$ by $(1,0)$. But $UV$ sends $z$ to $2z+1$ and
$VU$ sends it to $2z+3/2$. Interchanging the letters writes a bit.
With $m$ such pairs their total contribution, relative to using
only $UV$, is half the binary integer whose bits choose $VU$,
most significant bit first.

Put $J=120$. With each $P$ independently chosen to be $UV$ or $VU$,
consider two words of length 840:
\begin{equation}\label{eq:twoforms}
 \begin{array}{c|l|c}
     &\text{word}&(\Delta a,\Delta b)\\\hline
  L & U P^{2J-1}V U^{3J} & J(-1,3)\\
  R & V P^{3J-1}U V^J    & J(5,-1)
 \end{array}
\end{equation}
The first can run from $(J,0)$: after $U$ both coordinates are
positive, the pairs make $2J-1$ twos and the next $V$ brings the
number of twos to $3J$. The second runs from $(0,J)$ by the same
count: after $V$ and the pairs there are $3J+1$ twos and $J-1$
threes, and the next $U$ supplies the last three. Increasing either
initial coordinate preserves feasibility. The net changes give the
converse lower bounds on the coordinate spent.

Take $\sigma=MTIK$ with pairwise coprime factors
\[
       M=8796093022193,\quad T=724687,\quad
       I=326975,\quad K=333853 .
\]
Call the residue modulo $M$ the phase. The other three residues are
a clock and two vertex numbers. Each word starts and ends at phase
$R_0=87654321$. We need three versions of each word. All advance
the clock by one; the versions respectively increment neither vertex
number, the first, or the second. The slopes modulo $TIK$ are one,
since $27^J\equiv2^J$ and $32^J\equiv3^J$ there. The binary choice
above can prescribe any translation modulo $\sigma$: the half unit
and the suffix multiplier are units, and even $2^{2J-1}>\sigma$.
We must also ensure that words cannot be spliced halfway through.

\paragraph{The finite phase check.}
Here are reproducible choices. An entry gives the switches of a
word in~\eqref{eq:twoforms} as a hexadecimal integer. Read its bits
from the high end, padding on the left to $239$ or $359$ bits.
A zero means $UV$. Join the two lines of each entry before conversion.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccrl@{}}
\toprule
Stroke&Increment&Fourth phase&Switches\\
\midrule
$L$&--&394444446&\texttt{3447a9465f121f7f16dbf4208135}\\
&&&\texttt{3add103a09642045eb59b4e657029}\\
\addlinespace[3pt]
$L$&first&2932381624684&\texttt{290a223b0f7f93b9236c7cd40db933}\\
&&&\texttt{1874801dbecde3fe46da65ff116721}\\
\addlinespace[3pt]
$L$&second&350617287&\texttt{78db9653c6ac107449d26bd2a39311}\\
&&&\texttt{d0c92047140b5a76b0f1f6cd2d788e}\\
\addlinespace[3pt]
$R$&--&311659813&\texttt{2685f4d408d284406b0bcda642da67b44f85f8988da42}\\
&&&\texttt{5e0eb97216076b4ef0e60d23393ac92daa7c33f19b981}\\
\addlinespace[3pt]
$R$&first&5864373674609&\texttt{73f0e78772b4694d3b823b66d8a441fa4401a0d85fd6c}\\
&&&\texttt{9fe64dad6414af1faf59451ed5fcf7e501d0b59e15863}\\
\addlinespace[3pt]
$R$&second&6597420383934&\texttt{5d56532b3d1003441dfc6808f7edbc97211dabc8dc310}\\
&&&\texttt{7c674e535b94c779dc3f3876c364d520b09915538c430}\\
\bottomrule
\end{tabular}
\end{center}

Let $F$ be the set of phases visited along the six words from
$R_0$, including the endpoints. Iteration of the two displayed
affine maps gives $|F|=4055$ and the following checks.
\begin{enumerate}
\item Each word returns to $R_0$ only at the end. The six phases in
the table occur only at the indicated fourth letters. The other
residues have the stated increments (test the two inputs 0 and 1).
\item Of the 16 four-letter words, exactly the six listed beginnings
stay in $F$. No nonempty shorter prefix staying in $F$ returns to
$R_0$.
\item At each prefix of length $4,\ldots,839$ of each listed word,
the alternative next letter goes outside $F$.
\end{enumerate}
Thus any path confined to $F$ from $R_0$ back to $R_0$ is a
concatenation of the six words. At the fourth letter one can test
which word was chosen and what the residues were at its start:
both letter actions are invertible modulo $\sigma$.

\subsection{One stroke per clock revolution}

When the phase is $R_0$ and the clock is zero, require the two
vertex numbers to be consecutive vertices of the graph, with the
first just executed and the second about to execute. Impose the edge's
balance test here. Allow also the pairs $(0,2)$ at the start and
$(279,0)$ at the finish. The zero is not a vertex.

Up to clock reading $360000$ use the second vertex to prescribe the
stroke and allow increments only on the first. At that reading require
equality. From there to the end of the revolution use the first vertex
and allow increments only on the second. The checks on a word's choice
are made at its fourth letter as above, with the new rule applying
from $360000$ inclusive. Each interval is longer than both $I$ and
$K$, so we can set the changing number arbitrarily. Thus we copy the current vertex,
then choose its successor. No change of stroke is possible during
these $T$ words.

At clock zero let $(a,b)=JT(x,w)$. By~\eqref{eq:twoforms} one
revolution carries out exactly one stroke. The empty-balance checks
are $a=0$ or $b=0$. At a genuine check of $b=0$ we also know $a$ is
even. In what follows we can impose this extra condition.
There is one useful detail at the finish: \emph{the very last
fraction need not be checked on the data}. For the first vertex
to read 279 at the finish, it had to read 279 at the handover, when
it agreed with the unchanged second vertex. Thus we were already
at the halt vertex at the start of this revolution.

\subsection{Packing the residue and the exponents}

Write $H_0$ for the residue with phase $R_0$, clock zero and vertex
numbers $(279,0)$. Encode $Y=2^a3^b$ in a length $n$ by
\begin{equation}\label{eq:packing}
     n+B=SY+t,\qquad 0\le t\le300\sigma,\qquad
     z=H_0+2t\pmod{\sigma}.
\end{equation}
The slot $t$ can descend by $\sigma$ without affecting $z$. For
$j=2,3$ respectively take
\[
\begin{aligned}
 C_2&=282067983912595243979024493873802,\\
 C_3&=421584136979875058803620274305266.
\end{aligned}
\]
They satisfy $200j\sigma\le C_j\le210j\sigma$ and
$2C_2\equiv H_0$, $2C_3\equiv H_0+3\pmod{\sigma}$.
Set
\[
           \xi=B+4C_2-3C_3,\qquad \chi=B+3C_2-2C_3 .
\]
In the direction we are travelling a fraction goes from $n$ to $m$,
and the length equation becomes
\[
        j(m+B)=(j+1)(n+B)+C_j.
\]
If the new slot is $t'$, we want
\begin{equation}\label{eq:trade}
         jt'=(j+1)t+C_j,\qquad jY'=(j+1)Y .
\end{equation}
The first equality gives exactly the action of $U$ or $V$ on $z$
by the two congruences. The second gives its action on the data.

\paragraph{Marking slots.}
Choose distinct primes $q_t>10000\sigma$, one per slot. By the
Chinese remainder theorem choose $B>10000\sigma$ and then
$S>4B+1000\sigma$ with
\[
\begin{array}{lll}
 6\sigma\mid B, & B\equiv t\pmod{q_t}&\text{for every }t,\\
 \sigma\mid S, & S\equiv0\pmod{q_t}&\text{for every }t,\qquad
 S\equiv1\pmod6 .
\end{array}
\]
Thus $q_t\mid n$ in~\eqref{eq:packing}, and $Y\ge1$ gives $n>2\chi$.
To check the constants in Lemma~\ref{lem:length}, use $6\sigma\mid B$,
$2(\chi-\xi)=401\sigma+3$ and
$-196.138<(\xi-B)/\sigma<-196.137$.

\paragraph{The legal lengths $\mathcal L$.}
Include every positive multiple of $\sigma$. Include any other
positive integer $n$ if and only if some slot $0\le t\le300\sigma$
passes all the following tests:
\begin{enumerate}
\item $q_t\mid n$.
\item The phase of $z=H_0+2t\bmod\sigma$ belongs to $F$. The clock
and vertex numbers are checked at $R_0$ and at the six fourth
phases as in the preceding subsection. At all other phases they
are unrestricted.
\item At an inspection slot, that is,
$100\sigma\le t\le110\sigma$ and $t\equiv-1\bmod6$, impose also
the empty-balance test if one is due. For $a=0$ require $2\mid n$;
for $b=0$ require $3\mid n$.
\end{enumerate}
These are tests on $n$ alone, of period $6S$. At an inspection
slot, \eqref{eq:packing} gives $n\equiv Y-1\pmod6$. The first
balance test says $Y$ is odd; the second says $Y\equiv1\bmod3$,
equivalent to $b=0$ and $a$ even.

\paragraph{The input length.}
Choose $t$ in $[200\sigma,201\sigma)$ with phase $R_0$, clock
zero and vertex numbers $(0,2)$. There is one such slot since
$\sigma$ is odd. Take $a=JT\cdot14\cdot2^i$ and $b=0$. The
length given by \eqref{eq:packing} is $m_*$. It is computable,
belongs to $\mathcal L$ and is not a multiple of $\sigma$.

\paragraph{Why the tests suffice.}
Reverse a path from $\sigma$ to $m_*$. Starting at $m_*$, we keep
the form~\eqref{eq:packing} until the first multiple of $\sigma$.
Indeed, a legal landing off the multiples must use a slot prime
$q_{t'}$. Reduce the equation for the move
modulo this prime. For a descent it gives $t=t'+\sigma$; for a
fraction it gives the first equality in~\eqref{eq:trade}. These are
equalities because both sides are smaller than $q_{t'}$. In
particular all choices of a witnessing slot give the same $t'$.
Substitution and $(j,S)=1$ then force the second equality, including
exact divisibility. Every fraction lands at or above $200\sigma$,
and to land at or below $300\sigma$ it must leave at or below
$100\sigma$. The intervening descents cannot miss an inspection,
since $\sigma\equiv1\pmod{12}$.

A descent cannot be the first move onto a multiple of $\sigma$.
For a fraction landing there we may compute the residue directly as
$H_0+2(m+B)\equiv H_0\bmod\sigma$, without a slot prime.
Indeed $\sigma\mid S,B$, and the length equation still gives the
prescribed affine action on this residue. The preceding phase
cannot be $R_0$, since neither single letter returns to $R_0$.
Thus no balance test is due at that last step. The argument at the
end of the previous subsection certifies halting without using the
last division on $Y$.

\paragraph{Realizing a computation.}
Start at $m_*$. From a high slot descend until $t<12\sigma$ and
$12\mid n+\chi$. This is possible because $\sigma\equiv1\bmod12$.
For the prescribed fraction $j\mid Y$; also
$C_j\equiv(j+1)(\chi-B)\pmod j$, so the new slot in~\eqref{eq:trade}
is integral. It lies between $200\sigma$ and $300\sigma$.
The construction satisfies both the balance tests and the required
$2j\mid n+\chi$. On reaching $H_0$ the length is a multiple of
$\sigma$ and can descend to $\sigma$. Reversing the path proves
Lemma~\ref{lem:length}.

\section{Proofs in Lean}\label{sec:verification}

The reduction in Theorem~\ref{thm:plane} is formalized in Lean.
Links to our
sources refer to revision
\href{https://github.com/forever-and-ever/math/tree/c19d50e861d1edb638070f77beffab5ca4d7888e}{\texttt{c19d50e}}
of~\cite{Lean}.

\paragraph{Source of undecidability.}
We use the
\href{https://github.com/j49liu/matrix_mortality_lean/blob/aada88d44685f75d360fd2ca273563d97ab354d2/Mortality/SourceMachine/U2Table.lean}{table of $U_2$}
in the Lean development of~\cite{Q}. To see exactly which hardness
statement is used, take the computable many-one reduction from
halting on input zero to their family, in
\href{https://github.com/j49liu/matrix_mortality_lean/blob/aada88d44685f75d360fd2ca273563d97ab354d2/Mortality/SourceMachine/LeanWangMortality.lean}{\code{LeanWangMortality}}.
Their \href{https://github.com/j49liu/matrix_mortality_lean/blob/aada88d44685f75d360fd2ca273563d97ab354d2/Mortality/Main.lean}{\code{mortalityFamily\_iff\_u2Halts}}
identifies this predicate on the input number with halting of $U_2$.
Finally \planar{Carry}{Scale.exact\_input} identifies the latter with
a path \emph{from} the input length to $\sigma$ in a graph of the
form given in Appendix~\ref{sec:source}. Both endpoints are legal.
Reversing the path gives Lemma~\ref{lem:length}.

\paragraph{The planar reduction.}
\planar{ShuttleEnd}{ShuttleEnd} proves the fixed-family theorem
end to end. In particular \code{mortal\_iff} allows all products,
\code{effective} proves primitive recursiveness of the rank-one input,
and \code{planar\_4} excludes a computable decider even with the other
three matrices fixed. The more specific fixed-image property follows
from the definition of \code{query} there. The arithmetic certificate
in Lemma~\ref{lem:division} is part of this proof. The formal phase
test uses three residue tables containing the set $F$ of
Appendix~\ref{sec:source}; it checks that even this larger set of
permitted phases forces the six words.

\paragraph{Reproduction.}
Run \code{scripts/check-planar.sh frontier} from the repository root
at the indicated revision. The planar development pins Lean 4.31.0
and the companion development in~\cite{Q}. The check compares
transitive axiom dependencies with the recorded lists. The only
axioms used are propositional extensionality, classical choice and
soundness of quotient types.

\paragraph{Provenance.}
Astra 6.3, elicited by Evgeny Naumov, discovered the
proof of Theorem~\ref{thm:plane}. Astra 6.3, Claude Fable 5.2
and Gemini 4 Neon wrote and revised the combined preprint~\cite{Combined}.
This article develops its planar argument separately, with review
by Claude Fable 5.2 and Gemini 4 Neon.
Section~\ref{sec:distance} and Appendix~\ref{sec:source} share
the arithmetic of the companion paper~\cite{Pair}. The construction
of the three fixed projective maps in Section~\ref{sec:plane} is
specific to the planar reduction.

\end{document}